\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[The degree pair $(126,84)$ in the plane Jacobian problem]{The degree pair $(126,84)$ in the plane Jacobian problem:\\ the point $(16/3,10)$ is not a regular corner}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{20 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, two shapes have
maximal degree $126$. One of them consists of the standard $(3,2)$-pairs of degrees $(126,84)$
whose chain of corners is $(12,30)$, $(16/3,10)$, $(11/6,3)$. We show that $(16/3,10)$ is not a
regular corner of any $(3,2)$-pair in $K[x^{\pm1/3},y]$; hence no such pair exists, and the
shape of maximal degree $144$ of the same list whose chain passes through $(16/3,10)$ does
not occur either. The proof
uses only the propositions of Guccione--Guccione--Valqui on regular corners, applied to every
root of the edge polynomial at that corner and not only to the root which generates the next
corner of the chain, together with elementary arithmetic, which is reproduced by an ancillary
script. The other shape of maximal degree $126$ is the subject of a companion note. The
argument has not yet been examined by specialists.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L^{(l)}=K[x^{\pm1/l},y]$,
$[P,Q]=P_xQ_y-P_yQ_x$ and $(m,n)=(3,2)$. We use the notation of \cite{GGV1}: $v_{\rho,\sigma}$,
$\ell_{\rho,\sigma}$, $\st_{\rho,\sigma}$, $\en_{\rho,\sigma}$; the interval of directions
$I=\,](1,-1),(1,0)]$; \emph{$(m,n)$-pairs} in $L^{(l)}$ and their \emph{regular corners}
\cite[Definitions 4.3 and 5.5]{GGV1}. For a regular corner $((a/l,b),(\rho,\sigma))$ of $(P,Q)$
we write $\ell_{\rho,\sigma}(P)=x^{k/l}p(z)$ with $z:=x^{-\sigma/\rho}y$, and we distinguish, as in
\cite[Section 5, before Remark 5.9]{GGV1}: Case I, $[\ell_{\rho,\sigma}(P),\ell_{\rho,\sigma}(Q)]\ne0$;
Case II, the bracket vanishes and $p$ has at least two distinct linear factors; Case III,
the bracket vanishes and $p=\mu(z-\lambda)^r$ with $\lambda\ne0$. One always has
$v_{1,-1}(\st_{\rho,\sigma}(P))\ne0$ (loc.\ cit.); Case II is called II.a) if this number is
negative and II.b) if it is positive.

\begin{theorem}\label{main}
No $(3,2)$-pair in $L^{(3)}$ has a regular corner at the point $(16/3,10)$.
\end{theorem}
\begin{corollary}\label{cor}
There is no standard $(3,2)$-pair $(P,Q)$ whose chain of corners, in the sense of
\cite[Theorem 2.20]{GGV4}, contains $A_i=(16/3,10)$ with $l_i=3$. In particular the following
two shapes of \cite[Section 6]{GGV4} do not occur:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item the chain $(12,30)$, $(16/3,10)$, $(11/6,3)$, of degrees $(126,84)$;
\item the chain $(12,36)$, $(12,30)$, $(16/3,10)$, $(11/6,3)$, of maximal degree $144$.
\end{enumerate}
\end{corollary}
\begin{proof}
By items (3) and (6) (or (9)) of \cite[Theorem 2.20]{GGV4}, $(A_i,(\rho_i,\sigma_i))$ is a regular
corner of the $(3,2)$-pair $(P_i,Q_i)$ in $L^{(l_i)}$, which contradicts Theorem~\ref{main}
when $l_i=3$. It remains to see that $l_i=3$ in (i) and (ii). Let $A_{i-1}=(12,30)$; in (i),
$i=1$ and $l_0=1$; in (ii), $i=2$, and $l_1=1$ because $l_1$ is $l_0=1$ in Case II.a) and
$\operatorname{lcm}(\rho_0,1)$ in Case II.b), where $(\rho_0,\sigma_0)=(1,0)$ since $A_0$ and
$A_1$ have the same first coordinate and lie on the same edge. As $A_i\notin\mathbb Z^2$, the
corner $(A_{i-1},(\rho_{i-1},\sigma_{i-1}))$ is not of Case II.a) (item (7)), so item (8)
applies: $A_i$ lies on the line of direction $(-\sigma_{i-1}/\rho_{i-1},1)$ through
$(k_{i-1}/(ml_{i-1}),0)$, and so does $A_{i-1}=\frac1m\en_{\rho_{i-1},\sigma_{i-1}}(P_{i-1})$.
Since $A_{i-1}-A_i=(20/3,20)$, we get $(\rho_{i-1},\sigma_{i-1})=(3,-1)$ and
$l_i=\operatorname{lcm}(3,1)=3$.
\end{proof}
\begin{remark}
If $(P,Q)$ is a $(2,3)$-pair with a regular corner, then $(Q,P)$ is a $(3,2)$-pair with the
same regular corner \cite[Corollary 5.7]{GGV1}; so Theorem~\ref{main} also holds for
$(2,3)$-pairs.
\end{remark}

\section{The tools}
We use the following statements, for an $(m,n)$-pair $(P,Q)$ in $L^{(l)}$ and a regular corner
$((a/l,b),(\rho,\sigma))$.
\begin{enumerate}[label=(T\arabic*),leftmargin=3em]
\item\label{T1} \cite[Proposition 5.19]{GGV1}: the point $(a/l,b)$ is the first entry of a regular
corner of Case I or of Case II of a (possibly different) $(m,n)$-pair in $L^{(l)}$; in Case I,
$l-a/b>1$; in Case II, $\gcd(a,b)>1$. The directions of these corners are not larger than
$(\rho,\sigma)$ (proof of that proposition).
\item\label{T2} Case I. By \cite[Proposition 1.13]{GGV1},
$v_{\rho,\sigma}(P)+v_{\rho,\sigma}(Q)=\rho+\sigma$; moreover $\en_{\rho,\sigma}(P)=m(a/l,b)$ by
definition and $\en_{\rho,\sigma}(P)=\frac mn\en_{\rho,\sigma}(Q)$ \cite[Corollary 5.7(2)]{GGV1}.
Hence
\begin{equation}\label{dirI}
m\Bigl(\frac al\rho+b\sigma\Bigr)=\frac{m}{m+n}(\rho+\sigma),
\end{equation}
which determines $(\rho,\sigma)$, and $v_{\rho,\sigma}(P)=\frac{m}{m+n}(\rho+\sigma)$,
$v_{\rho,\sigma}(Q)=\frac{n}{m+n}(\rho+\sigma)$. By \cite[Proposition 5.13]{GGV1}, either
$\frac1m\st_{\rho,\sigma}(P)=(a'/l,0)$ with $a'\in\mathbb N$ (statement and proof), or
$\{\st_{\rho,\sigma}(P),\st_{\rho,\sigma}(Q)\}=\{(k/l,0),(1-k/l,1)\}$ with $k\in\mathbb N$.
\item\label{T3} Case II. By \cite[Proposition 5.14]{GGV1}, with $d:=\gcd(a,b)$,
$\bar a:=a/d$, $\bar b:=b/d$: $d>1$, and there is $\mu\in\mathbb N$ with $d\nmid\mu$,
$\mu\le l(bl-a)+1/\bar b$, such that $(\rho,\sigma)$ is the direction orthogonal to
$(\mu\bar a-l,\ \mu\bar bl-l)$; moreover $\rho/\gcd(\rho,l)\le b$. The point
$A':=\frac1m\st_{\rho,\sigma}(P)$ lies in $\frac1l\mathbb Z\times\mathbb N_0$ (proof of that
proposition), below $(a/l,b)$ on the line of direction $(-\sigma/\rho,1)$ through it, and
$v_{1,-1}(A')\ne0$ as recalled above. One has $\ell_{\rho,\sigma}(P)=\lambda R^m$ for a
$(\rho,\sigma)$-homogeneous $R\in L^{(l)}$ \cite[Remark 3.1 and Corollary 5.7]{GGV1}.
\item\label{T4} Case II.a). $(A',\operatorname{Pred}_P(\rho,\sigma))$ is a regular corner of
$(P,Q)$ \cite[Remark 5.11]{GGV1}.
\item\label{T5} Case II, roots. Let $\lambda\in K^\times$ be a root of $p$ of multiplicity
$m_\lambda$ with
\begin{equation}\label{thr}
m_\lambda\ \ge\ \frac ml\cdot\frac{a\rho+bl\sigma}{\rho+\sigma}.
\end{equation}
Then, with $l':=\operatorname{lcm}(\rho,l)$ and $\varphi(y):=y+\lambda x^{\sigma/\rho}$, the pair
$(\varphi P,\varphi Q)$ is an $(m,n)$-pair in $L^{(l')}$ with a regular corner at
$(\frac{k}{ml},0)+\frac{m_\lambda}{m}(-\frac\sigma\rho,1)$, of direction smaller than
$(\rho,\sigma)$ \cite[Proposition 5.18]{GGV1}.
\end{enumerate}
The use of \ref{T5} for a root other than the one continuing a chain, followed by \ref{T1}
and \ref{T2}, is the argument of \cite[Proposition 6.1]{GGV4}.

\section{Arithmetic}
In this section $(m,n)=(3,2)$. For a point $(a/l,b)$ we say that \emph{Case I is arithmetically
impossible} if, for the direction given by \eqref{dirI}, none of the starting points allowed
in \ref{T2} exists, and that \emph{Case II is arithmetically impossible below $(\rho_*,\sigma_*)$}
if no $\mu$ as in \ref{T3} gives a direction of $I$ smaller than $(\rho_*,\sigma_*)$.
\begin{lemma}\label{arith}
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]\sloppy
\item At $(16/3,10)$, $l=3$: Case I is arithmetically impossible (direction $(21,-11)$); the
directions allowed in Case II are $(12,-5)$ and $(2,-1)$.
\item At $C_1:=(5/6,1)$, $l=6$: $l-a/b=1$ and $\gcd(5,1)=1$.
\item At $C_2:=(8/6,2)$, $l=6$: Case I is arithmetically impossible (direction $(27,-17)$);
the only direction allowed in Case II below $(2,-1)$ is $(12,-7)$.
\item At $(9/12,1)$, $l=12$: Case I is arithmetically impossible (direction $(16,-11)$), and
$\gcd(9,1)=1$.
\item At $C_4:=(14/6,4)$, $l=6$: Case I is arithmetically impossible (direction $(57,-32)$), and
so is Case II below $(2,-1)$.
\item At $C_5:=(17/6,5)$, $l=6$: Case I is arithmetically impossible (direction $(144,-79)$),
and $\gcd(17,5)=1$.
\item At $(7/3,4)$, $l=3$: Case I is arithmetically impossible (direction $(57,-32)$), and
$\gcd(7,4)=1$.
\item At $(11/3,6)$, $l=3$: Case I is arithmetically impossible (direction $(87,-52)$), and
$\gcd(11,6)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Direct computation; for instance in (c), \eqref{dirI} reads
$(\frac43-\frac15)\rho+(2-\frac15)\sigma=0$, so $(\rho,\sigma)=(27,-17)$, $v(P)=6$, $v(Q)=4$,
and $\frac{27}{6}\cdot3a'=6$, $\frac{27}{6}k=4$, $\frac{27}{6}k=6$ have no integer solution; in
Case II, $d=2$, $(\bar a,\bar b)=(4,1)$, the direction is orthogonal to $(4\mu-6,6\mu-6)$ with
$\mu$ odd, $\mu\le25$: $\mu=1$ gives no direction of $I$, $\mu=3$ gives $(2,-1)$, $\mu=5$ gives
$(12,-7)$ with $\rho/\gcd(\rho,6)=2\le2$, and $7\le\mu\le25$ violates $\rho/\gcd(\rho,6)\le2$. All
items are checked by the ancillary script.
\end{proof}
By \ref{T1}, \ref{T2}, \ref{T3} and Lemma~\ref{arith}(b),(e),(f),(g),(h):
\begin{equation}\label{dead}
\begin{minipage}{0.86\textwidth}
none of the points $C_1$, $C_5$ $(l=6)$, $(7/3,4)$, $(11/3,6)$ $(l=3)$ is the first entry of
a regular corner of a $(3,2)$-pair in $L^{(l)}$, and $C_4$ $(l=6)$ is not the first entry of
a regular corner of direction smaller than $(2,-1)$.
\end{minipage}
\end{equation}
\begin{lemma}\label{C2}
No $(3,2)$-pair in $L^{(6)}$ has a regular corner at $C_2=(8/6,2)$ of direction smaller than
$(2,-1)$.
\end{lemma}
\begin{proof}
By \ref{T1} and Lemma~\ref{arith}(c) there would be a $(3,2)$-pair $(P',Q')$ in $L^{(6)}$ with
a regular corner $(C_2,(12,-7))$ of Case II. Put $z:=x^{7/12}y$. The point $A'$ of \ref{T3}
is $C_2-h(7/12,1)$ with $h\in\{1,2\}$ and lies in $\frac16\mathbb Z\times\mathbb N_0$, so $h=2$
and $A'=(1/6,0)$. Thus $\ell_{12,-7}(P')=x^{1/2}p(z)$ with $\deg p=6$, $p(0)\ne0$. Since
$x^{1/2}z^i\in L^{(6)}$ only for $i$ even, and since $\ell_{12,-7}(P')$ is a cube by \ref{T3},
$p=\lambda'(z^2-c)^3$ with $c\ne0$. A root $\lambda$ of $z^2=c$ has $m_\lambda=3$, and the
right-hand side of \eqref{thr} is $\frac36\cdot\frac{8\cdot12-2\cdot6\cdot7}{5}=\frac65$. By
\ref{T5} some $(3,2)$-pair in $L^{(12)}$ has a regular corner at
$(\frac16,0)+(\frac7{12},1)=(9/12,1)$, which contradicts \ref{T1}, \ref{T2} and
Lemma~\ref{arith}(d).
\end{proof}

\section{Proof of Theorem~\ref{main}}
Assume that some $(3,2)$-pair in $L^{(3)}$ has a regular corner at $A_1:=(16/3,10)$. By \ref{T1}
and Lemma~\ref{arith}(a) there is a $(3,2)$-pair $(P,Q)$ in $L^{(3)}$ with a regular corner
$(A_1,(\rho,\sigma))$ of Case II, with $(\rho,\sigma)\in\{(12,-5),(2,-1)\}$. Let
$A'=(a'/3,b')$ be the point of \ref{T3}.

\emph{The direction $(12,-5)$.} Here $A'=A_1-h(5/12,1)$ with $0<h\le10$, and
$A'\in\frac13\mathbb Z\times\mathbb N_0$ forces $h\in\{4,8\}$: $A'=(11/3,6)$ or $A'=(2,2)$.
The second is excluded by $v_{1,-1}(A')\ne0$. In the first, $v_{1,-1}(A')<0$, so we are in
Case II.a) and $(11/3,6)$ is the first entry of a regular corner by \ref{T4}, contrary to
\eqref{dead}.

\emph{The direction $(2,-1)$.} Put $z:=x^{1/2}y$. Now $A'=A_1-h(1/2,1)$ with $h$ even, so
$b'\in\{0,2,4,6,8\}$ and $A'=(\frac13+\frac{b'}2,b')$. The line of the edge meets the first
axis at $(1/3,0)$, so $\ell_{2,-1}(P)=x\,p(z)$ with $p=z^{3b'}\tilde p(z)$, $\tilde p(0)\ne0$,
$\deg\tilde p=3(10-b')$. Since $x\,z^i\in L^{(3)}$ only for $i$ even, and since
$\ell_{2,-1}(P)$ is a cube by \ref{T3},
\[
\tilde p(z)=\lambda'\prod_{i}(z^2-c_i)^{3\mu_i},\qquad c_i\in K^\times\text{ distinct},\quad
\mu_i\ge1,\quad \sum_i\mu_i=\frac{10-b'}{2}\le5 .
\]
The right-hand side of \eqref{thr} is $\frac33\cdot\frac{16\cdot2-10\cdot3}{1}=2$, so every
root $\lambda$ of $\tilde p$, of multiplicity $3\mu_i\ge3$, satisfies \eqref{thr}. By \ref{T5},
for every $i$ some $(3,2)$-pair in $L^{(6)}$ has a regular corner at
\[
C_{\mu_i}=\bigl(\tfrac13,0\bigr)+\mu_i\bigl(\tfrac12,1\bigr)=\Bigl(\frac{2+3\mu_i}{6},\,\mu_i\Bigr),
\]
of direction smaller than $(2,-1)$. By \eqref{dead} and Lemma~\ref{C2}, $\mu_i\notin\{1,2,4,5\}$,
so $\mu_i=3$ for every $i$. Then $\frac{10-b'}{2}$ is a positive multiple of $3$, hence
$b'=4$ and $A'=(7/3,4)$. Since $v_{1,-1}(A')<0$ we are in Case II.a), and $(7/3,4)$ is the
first entry of a regular corner by \ref{T4}, contrary to \eqref{dead}. \qed

\begin{remark}
The corner $C_3=(11/6,3)$, which continues the chain of \cite{GGV4}, passes the tests used
here: Case I is arithmetically possible there, with direction $(12,-7)$ and
$\st(Q)=(1/6,0)$, $\st(P)=(5/6,1)$. In the shapes of Corollary~\ref{cor} one has $b'=0$
(Case II.b)), the multiplicities $\mu_i$ add up to $5$, and the contradiction comes from the
roots other than the one continuing the chain, whose multiplicities add up to $2$.
\end{remark}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} Theorem~\ref{main} and
Corollary~\ref{cor}. The inputs are \ref{T1}--\ref{T5}, that is
\cite[Propositions 1.13, 5.13, 5.14, 5.18, 5.19, Corollary 5.7, Remarks 3.1, 5.11]{GGV1},
and \cite[Theorem 2.20]{GGV4} for the corollary.
\item \textbf{Verified by exact computation:} Lemma~\ref{arith} and the numerical values in
the proofs (ancillary file \texttt{verify\_126\_84.py} in the folder \texttt{anc}; Python
standard library only).
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself. The other
shape of maximal degree $126$ in \cite{GGV4}, of degrees $(84,126)$, is treated in the
companion note \cite{N3}, by a different method which rests on more inputs. The completeness
of the list of \cite{GGV4} is not re-examined here.
\item The argument has been checked only by the author with AI assistance (Claude,
Anthropic); it has not been validated by professionals.
\end{itemize}

\end{document}